\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\hypersetup{pdftitle={Signed disk counts under toric degeneration},pdfauthor={Christopher D. Long}}
\title{Signed disk counts under toric degeneration}
\author{Christopher D. Long}
\date{15 December 2026\\[3pt]{\small Revised 17 December 2026}}
\begin{document}
\maketitle
\begin{abstract}
For a polarized projective smoothing of a normal toric Fano variety we classify all Maslov-two disks of each vertex winding through a given boundary output on the transported central torus. Coordinate intersection numbers give a global affine chart for each winding. A boundary Hilbert transform gives uniqueness, and the marked evaluation has degree $+1$ in the transported Lie spin structure. For a terminal central fibre these families exhaust the potential. The higher-index proof avoids compactness across singular fibres. A second proof treats Chern number one. We verify terminality for the superpotential polytopes of all reduced top-cell plabic charts of ordinary Grassmannians.
\end{abstract}

\section{Disk classes and boundary windings}
Let $N$ be the cocharacter lattice of a $d$-dimensional torus, $M=N^*$, and $P\subset N_{\mathbb R}$ the convex hull of the primitive inward facet normals of a centred monotone moment polytope. The signed potential in the spin and boundary conventions fixed below is
\[
                     W_L(y)=\sum_{v\in\operatorname{Vert}P}y^v
         \qquad\text{if }P\cap N=\{0\}\cup\operatorname{Vert}P.
\]
The result is for the specified transported torus. The lattice condition is the terminal condition for the toric Fano variety. The proof actually computes all vertex classes before imposing terminality.

Galkin and Mikhalkin \cite[Section 3, Theorem 1 and Remark 4.3]{GM} give the Newton-polytope theorem and the terminal consequence with disk counts taken modulo two. An odd degree alone cannot give the displayed formula over $\mathbb C$. Signed basic classes have also been studied. Nishinou--Nohara--Ueda \cite[Theorem 1.2]{NNU} compute potentials under a small-resolution hypothesis. Cho--Kim--Kim--Park \cite[Proposition 3.13, Definition 3.22, Proposition 3.25 and Lemma 3.27]{CKKP} prove monotonicity in their setup and give a positive count for a basic class for each facet. Their refined potential records whether some class at a given winding has nonzero count, avoiding cancellation between classes. We do not claim the first positive count for a basic class. Our question is whether for the integrable structure on the nearby fibre one can determine the entire one-marked space for a vertex winding, including all relative classes with that winding. We also treat the possible zero winding under terminality, including Chern number one. We find every actual disk in a vertex class and follow its oriented evaluation from a regular disk in a smooth open set. The sign input is \cite[Theorem 11.1(3) and its proof]{FOOO}.

\par\smallskip\noindent\textbf{Reading guide.} Sections 2--6 prove the geometric theorem in higher index. Section 7 gives the independent limit argument. Sections 8--9 treat plabic charts. The example and audit at the end record tests and limitations. No claim of priority or of general homological mirror symmetry is made.

\section{Geometric hypotheses and theorem}\label{setup}
Fix a full-dimensional lattice polytope $P$ containing zero in its interior, with primitive vertices. Use the polar convention
\[
             Q=\{a\in M_{\mathbb R}:\langle a,v\rangle\ge-1
                       \text{ for all }v\in P\}.
\]
Suppose $\pi:\mathcal X\subset\mathbb P^{s-1}\times\Delta\to\Delta$ is a flat projective family over a disk with smooth Fano fibres $X_t$ for $t\ne0$. Assume the following.
\begin{enumerate}
\item $X_0$ is the normal toric variety of the fan over the faces of $P$, with its monomial embedding of polytope $rQ$ for an integer $r>0$. We take $r$ sufficiently divisible. The coordinates are $Z_a$, $a\in A=rQ\cap M$, with $Z_a=c_a\chi^a$ on the dense torus up to common scale, $c_a\ne0$. The Fubini--Study metric is diagonal in these coordinates.
\item On the smooth fibres the hyperplane class is $r c_1(TX_t)$. Normalize the ambient Fubini--Study form $\omega$ by line area one. In this normalization the expected basic disk area is $r$.
\end{enumerate}
The finite divisibility requirement used for coordinates is specified in Section~\ref{chart}. Only one sufficiently large embedding is needed. For high powers of a relative polarization, relative Serre vanishing and base change allow a monomial basis on the central fibre to be lifted to a frame of sections after shrinking the base. Use that frame for the complete embedding.

Let $L_0$ be the zero moment fibre in $X_0$. Transport it to $L_t$ along a short positive real segment by the symplectic connection of the embedded family. Transport the Lie framing and its spin structure as well. Identify $H_1(L_t;\mathbb Z)=N$ by transport, and use positive boundary winding and weight $y^{\partial\beta}$. The potential sums the oriented one-boundary-mark evaluation degrees in Maslov index two, with the common area factor suppressed.

\begin{theorem}\label{thm}
For all sufficiently small $t>0$, $L_t$ is monotone. For the integrable structure of $X_t$, every Maslov-two disk has boundary in $P\cap N$. For each vertex $v$, the one-marked disks of winding $v$ form one regular family, with evaluation an orientation-preserving diffeomorphism onto $L_t$.

If $P\cap N=\{0\}\cup\operatorname{Vert}P$, these are all the Maslov-two disks, and the signed potential is the vertex sum. When $1\notin c_1(TX_t)(H_2(X_t;\mathbb Z))$, this follows without Section~\ref{compact}. For general index we use Section~\ref{compact}.
\end{theorem}

\section{Relative intersection numbers in the smooth fibre}\label{relative}
The family is smooth over the base near the smooth points of the central fibre, by flatness and the smooth-fibre criterion. On any compact part of that locus the horizontal flow therefore exists for uniform small time. The product Kähler form restricts to $\omega$ vertically, and the horizontal flow preserves this restriction. In particular $L_t$ is Lagrangian and avoids every coordinate hyperplane for small $t$, since $L_0$ does.

Write $b_a(\beta)$ for the relative first Chern number of $\mathcal O(1)$ with the nonvanishing boundary section $Z_a$. On holomorphic disks it counts zeros with multiplicity. Use the torus orientation to trivialize the complex determinant of the tangent bundle along $L_t$. Its relative first Chern number is $\mu/2$. Both constructions give linear functionals on relative homology. If $w=\partial\beta\in N$, the argument principle gives
\[
                  b_a(\beta)-b_0(\beta)=\langle a,w\rangle. \tag{1}
\]
Indeed $Z_a/Z_0$ on the transported torus is homotopic through nonzero functions to a constant times $\chi^a$.

\begin{lemma}\label{book}
For each relative class in a nearby smooth fibre,
\[
             \int_\beta\omega=b_0(\beta)=r\mu(\beta)/2.
                                                        \tag{2}
\]
\end{lemma}
\begin{proof}
First compare area with $b_0$. On $Z_0\ne0$ choose the unit Hopf lift with zeroth coordinate positive real. Its connection form $\alpha$ in units of turns satisfies $d\alpha=\omega$. On $L_0$ this form is zero, since its angular part is the average of the weights $a$ with masses $h_a|Z_a|^2/\sum_b h_b|Z_b|^2$ for diagonal metric entries $h_b>0$, and that is the centred moment map. Its periods stay zero on $L_t$ by Stokes on the cylinder swept out by a loop. The cylinder lies in $Z_0\ne0$ and its two tangent directions are horizontal and vertical, so its symplectic area is zero. Relative Chern--Weil gives the first equality. Explicitly a unit lift over a disk differs on the boundary from the specified lift by a phase of degree $b_0$. Stokes on the disk gives the same formula.

For the second equality it suffices to test on closed classes and on relative classes whose boundaries span $N_{\mathbb R}$, by the relative exact sequence. On closed classes this is the assumed polarization identity. We now construct the remaining test classes.

For each primitive ray $v$ use the smooth toric open set made up of the dense torus and the open orbit of the corresponding divisor. It is $\mathbb C\times(\mathbb C^*)^{d-1}$. Fixing the other coordinates and filling the first circle gives the basic disk $D_v$ with boundary $v$ and Maslov index two, by the single rotating real tangent line. Along this disk $Z_0$ has a zero of order $r$. Indeed a weight $a$ on the corresponding facet satisfies $\langle a,v\rangle=-r$ and $Z_0/Z_a$ has order $r$. The disk is contained in the smooth locus and can be transported as a smooth disk with boundary on $L_t$. Its Maslov index and relative Chern number are unchanged by continuity of the bundle pairs and their boundary data. The vertices span $N_{\mathbb R}$, as required. Equality over $\mathbb R$ gives equality of the original numerical functionals.
\end{proof}

Consequently $L_t$ is monotone with minimal Maslov number two. For a holomorphic Maslov-two disk equations (1)--(2) give
\[
                \boxed{b_a=r+\langle a,w\rangle\ge0
                      \quad(a\in rQ\cap M).}                 \tag{3}
\]
As $rQ$ is a lattice polytope, polarity gives $w\in P$. If $w=0$ one can cap the boundary by an integral two-chain in $L_t$. The determinant trivialization extends over this cap. The resulting closed class has Chern number one, impossible under the higher-index hypothesis. In particular vanishing winding is excluded by the integral Chern group, with no assumption on a lift of the loop to a sphere.

\section{A projection adapted to each vertex}\label{chart}
Fix $v\in\operatorname{Vert}P$. Choose a basis $m_1,\ldots,m_d$ of $M$ with $\langle m_i,v\rangle=\delta_{1i}$. For sufficiently divisible $r$ there is $a\in A$ with
\[
             \langle a,v\rangle=-r,\qquad a+m_i\in A
                   \quad(1\le i\le d).                     \tag{4}
\]
Take $a=r a_*$ with $a_*$ a rational point in the relative interior of the facet of $Q$. All other slacks grow linearly in $r$, while the basis is fixed. There are finitely many vertices, so a common choice of $r$ suffices. This is the only extra size condition on the full monomial embedding.

In the affine chart $Z_a\ne0$ set $f_i=(c_a/c_{a+m_i}) Z_{a+m_i}/Z_a$ and write $f=(f_i)$. On the central toric open set for $v$ the map $f$ is the standard character chart for the chosen basis. The coordinate $Z_a$ is nonzero on this open set.

For every Maslov-two disk in $X_t$ of winding $v$, the denominator has no zero anywhere by (3). The first projected coordinate has one simple zero, and the others have none. This is a statement about the entire unknown disk. We have not assumed that the disk remains in a neighborhood of a central disk.

In the $f$-coordinates the torus $L_0$ is given by fixed radii $R_i>0$. The angular projection $L_t\to(\mathbb R/2\pi\mathbb Z)^d$ is a diffeomorphism for small $t$ since it is $C^1$-close to the original one in transported coordinates. Thus $f(L_t)$ is the graph
\[
         \log|f|=\log R+g_t(\arg f),\qquad
                   \|g_t\|_{C^j}\longrightarrow0
                   \quad\text{for each fixed }j .          \tag{5}
\]
The parametrization and $g_t$ depend smoothly on $t$. The functions $f_i$ on $L_t$ together determine the actual boundary point.

\section{Global uniqueness from a boundary equation}\label{hilbert}
Put the boundary mark at $1$ and the unique first-coordinate zero at $0$ by the unique domain automorphism with these requirements. A projected disk then has the form
\[
                  f_i(u(z))=R_i z^{\delta_{1i}}\exp F_i(z)
\]
for holomorphic logarithms, smooth up to the boundary. On $z=e^{i\phi}$ let $a(\phi)=\operatorname{Re} F(e^{i\phi})$, and let $c$ be the mean imaginary part modulo $2\pi$. Denote by $H$ the componentwise circle Hilbert transform, with Fourier multiplier $-i\operatorname{sgn}(l)$ at frequency $l$ and zero on constants. Holomorphicity gives $\operatorname{Im}F=c+Ha$ on the boundary, with a lift of $c$ chosen. Thus
\[
                   a(\phi)=g_t(\phi e_1+c+Ha(\phi)).      \tag{6}
\]
Here the letter $a$ in (6) denotes the real boundary function, independent of the facet weight in (4).

\begin{lemma}\label{unique}
For small $t$ and each $c$, there is at most one normalized marked disk of winding $v$ with that mean phase.
\end{lemma}
\begin{proof}
The transform has $L^2$ norm one by Parseval. The periodic lift of $g_t$ has Lipschitz constant $\delta_t<1$. For two solutions, (6) yields
\[
             \|a-a'\|_2\le\delta_t\|H(a-a')\|_2
                        \le\delta_t\|a-a'\|_2.
\]

The boundary real parts and hence the projected loops coincide. Equation (5) and angular injectivity on $L_t$ give equality of the actual boundary maps. All projective ratios $Z_b/Z_a$ for the facet weight $a$ are holomorphic on the entire disks by (3). They agree on the circle, so agree on the disk by the maximum principle. No global injectivity of $f$ off $L_t$ was used.
\end{proof}

\subsection*{Existence and the marked point}
It is important to distinguish $c$ from the output angle. We construct actual disks for every $c$ and prove that the output covers the torus exactly once.

Consider (6) in the real periodic Sobolev space $H^4(S^1;\mathbb R^d)$. The multiplier $H$ is bounded there. Composition on the right is smooth in the function, $c$ and $t$, by the Sobolev algebra property in dimension one and smooth periodicity of $g_t$. At $t=0$ the solution is zero and the derivative of left minus right with respect to the function is the identity. The implicit function theorem, compactness of the phase torus and the uniqueness estimate give solutions $a_{t,c}$ converging to zero in $H^4$, uniformly with their first $c$-derivatives. One may extend the short real parameter through zero to apply the theorem.

The functions $a_{t,c}+i(c+Ha_{t,c})$ have no negative Fourier modes. Their holomorphic extensions define projected disks as above, close in $C^2$ up to the boundary to
\[
          (R_1 e^{ic_1}z,R_2e^{ic_2},\ldots,R_de^{ic_d}).
\]
Changing a lift of $c$ has no effect after exponentiation. The family of central disks has compact union $K_v$ in the smooth ray chart. The map $(f,\pi)$ on the total space is locally biholomorphic there and injective on $K_v$. It is injective on a neighborhood of $K_v$ after shrinking. Otherwise two distinct points with the same image could converge to points of $K_v$, contradicting injectivity there and local invertibility. Its image contains a neighborhood of the compact projected family at $t=0$. The constructed disks therefore lift by this single local inverse. Their boundary lies on $L_t$ since the inverse there agrees with the known graph. The lifts are smooth by elliptic boundary regularity and have Maslov index two by continuous deformation.

The output angle is $c+(Ha_{t,c})(0)$, where $0$ means $\phi=0$. It is $C^1$-close to the identity on the phase torus, hence a degree-one local diffeomorphism and a diffeomorphism. Together with Lemma~\ref{unique} this establishes global existence and uniqueness at every output.

\section{Regularity and the evaluation sign}\label{sign}
At a central basic disk the linearized Cauchy--Riemann problem splits into one scalar line with boundary $i e^{i\phi}\mathbb R$ and $d-1$ lines with constant real boundary condition, up to constant rescalings and phases. These operators are onto. For example the holomorphic kernels have dimensions three and one respectively, by reflection or Fourier expansion, equal to their Fredholm indices. The parametrized kernel has dimension $d+2$. Adding one boundary mark and quotienting by the three-dimensional disk automorphism group leaves dimension $d$. Torus translations give surjective boundary evaluation. The simple zero and the mark give a smooth slice near each solution.

Surjectivity is open for the linearized operators in a smooth local trivialization of the bundle pairs. The lifts of Section~\ref{hilbert} converge in $C^2$ uniformly in $c$ to this compact regular family. Their boundary conditions converge as well. Hence every such disk on a sufficiently small smooth fibre is regular. The first coordinate has one simple zero, so no multiple-cover automorphism or isotropy factor occurs. The smooth family already constructed and the evaluation diffeomorphism give the full regular moduli space for this winding.

\par\smallskip\noindent\textbf{Absolute sign.} Use the orientation of the one-marked moduli space of Fukaya--Oh--Ohta--Ono \cite[Theorem 11.1(3)]{FOOO} with the torus-action trivialization. Their proof identifies the basic regular disk in $\mathbb C\times(\mathbb C^*)^{d-1}$, after scaling the radii, with the model $(\xi z,w_2,\ldots,w_d)$ and proves that its evaluation preserves orientation. This is precisely our central operator, with the same marked domain, boundary framing and evaluation. Alternatively the identical local problem occurs at the basic disks of the Clifford torus of $\mathbb P^d$. The identification need only hold on the smooth neighborhood of the disk. The orientation uses the framed real Cauchy--Riemann operator and the domain factors, which agree there. The cited proof also checks that a basis change of negative determinant reverses both orientations. In dimension one the index-two disk is the same one-variable model.

Along the short deformation use the spin structure from the transported Lie frame. The family of determinant lines has its continuous spin orientation by \cite[Proposition 4.1.1]{WW}. The factors from the tangent line of the mark and the inverse determinant of the automorphism group are held in the same order along the family. The slice is used for invertibility only. The derivative of evaluation remains invertible, so its sign is locally constant and remains $+1$. This argument fixes the absolute sign separately at every vertex. A different spin structure $\epsilon\in H^1(L;\mathbb Z/2)$ would multiply the term by $(-1)^{\epsilon(v)}$.

\par\smallskip\noindent\textbf{Higher-index conclusion.} In the terminal case with no Chern number one, (3) and the cap argument exhaust the disks. Relative monotonicity and orientability give minimal positive disk area $r$, and a sphere has area at least $2r$. Thus bubbling is excluded at this energy on the smooth fibre. The computed regular evaluation degrees are the signed Floer counts. This completes the part needed for Grassmannians.

\section{An independent compactness argument}\label{compact}
Here we prove the remaining index-one assertion and give a second exhaustion proof. We assume terminality throughout this section. In this proof one may use just local regular continuation of the central disks in place of the Hilbert transform. One must exclude loss of all disk energy to spheres, even when the boundary class is zero.

\subsection*{A fixed ambient boundary condition}
The subtorus $L_0$ lies in the full ambient projective moment torus $K$ obtained by fixing all homogeneous absolute-value ratios at their values on $L_0$. This is a compact Lagrangian of the ambient projective space, since all coordinates are nonzero. In contrast, when $d<s-1$ the smaller torus $L_0$ is not maximally totally real in that ambient space.

Let $i_t:L_0\to\mathbb P^{s-1}$ be the transported embeddings and $V_t$ their velocity along the image. Horizontality gives $\omega(V_t,di_t(\cdot))=0$. There is a smooth family of ambient Hamiltonians whose vector field agrees with $V_t$ along $L_t$. Indeed prescribe value zero on $L_t$ and first derivative $-\iota_{V_t}\omega$ there with the convention $\iota_{X_H}\omega=-dH$. This one-jet is compatible by the displayed orthogonality. Extend linearly in normal coordinates and use a cutoff in a smooth tubular neighborhood of the trace. The Hamiltonian flow $\Phi_t$ satisfies $\Phi_t i_0=i_t$ and converges smoothly to the identity.

For a sequence of integrable disks in $X_{t_j}$ of area $r$ with $t_j\to0$, composing with $\Phi_{t_j}^{-1}$ gives ambient disks with boundary in the fixed $K$, for the varying structures $\Phi_{t_j}^*J_{\rm std}\to J_{\rm std}$. Their energy is unchanged. Apply Frauenfelder--Zehmisch \cite[Theorem 1.1 and Sections 4.1--4.2]{FZ} in the compact smooth ambient space. The stable limit has total area $r$ and connected image. Its image is in $X_0$ by closedness of the family and convergence of the ambient diffeomorphisms. Every disk boundary lies in $L_0$, since all the pulled-back boundaries do. In the pointed-sphere case of collapsed boundary, the image meets $L_0$ by Hausdorff convergence. No compactness result with singular target is required.

\subsection*{Contacts in homogeneous coordinates}
Consider any nonconstant limiting disk, or a limiting sphere meeting the dense torus. At each point mapping to the toric boundary the orders of the characters define $w_z\in N$, since a character is a Laurent monomial in coordinate ratios on the dense torus. Pullbacks are meromorphic near the point. Here are details which also allow the contact to be singular.

Take a local holomorphic homogeneous lift with at least one nonzero coordinate at $z$. The weights of this embedding affinely generate the lattice, for example by (4). Coordinate ratios on the source are meromorphic and the character identities hold on the punctured neighborhood. Thus their orders give an integral homomorphism on $M$. If $h_b$ is the vanishing order of the lifted coordinate $Z_b$, then
\[
 h_b=h_0+\langle b,w_z\rangle,\qquad
 0=\min_{b\in A} h_b,\qquad
 h_0=-\min_{b\in rQ}\langle b,w_z\rangle=r\,g_P(w_z),
\]
where $g_P(x)=\inf\{s\ge0:x\in sP\}$. The last equality follows by polarity. At a boundary contact $w_z\ne0$, since otherwise every coordinate is nonzero and the point lies on the dense torus. The contact set is finite, since some interior point is in the torus and the boundary of a disk avoids all coordinate hyperplanes.

For a sphere its area is the total vanishing order of $Z_0$. For a disk the same is true by the centred Hopf lift in Section~\ref{relative}. These identities use the ambient projective line bundle even at singular points. Every contact thus costs at least $r$ by terminality, with equality only at a vertex. A nonconstant sphere meeting the dense torus must have at least two contacts. Indeed the sum of orders of each meromorphic character is zero, and with no contacts all characters are constant. A sphere through the dense torus therefore has area at least $2r$.

If all disk components are constant, a first nonconstant sphere reached from the boundary image meets $L_0$ and violates this bound. The same argument excludes the collapsed-boundary case. There is thus a nonconstant disk. It has at least one contact by the maximum principle applied to characters and inverses. It exhausts the area with a single vertex contact. There are no additional nonconstant components. The coordinates nonvanishing at that contact are exactly the weights of the corresponding facet. The toric orbit--face correspondence places the contact in the smooth open divisor orbit. In the resulting ray chart the disk is a basic disk by the maximum principle and the scalar Blaschke formula.

In particular some coordinate $Z_a$ from that facet is nonzero everywhere on the limit image. By Hausdorff convergence the original disks also avoid $Z_a=0$ for large $j$. This contradicts $b_a=r$ if their winding is zero. For the alternative local exhaustion proof, the only positive component is regular. With one boundary mark no stable constant branches remain, so convergence is smooth after reparametrization. Near each limit disk, the implicit function theorem for the sliced regular problem with parameters $t$ and output gives a unique solution, since central evaluation is a diffeomorphism. A sequence of additional disks would contradict this uniqueness.

\subsection*{Smooth-fibre sphere bubbles and the Floer count}
When the smooth fibre has Chern number one classes, the previous disk argument must be supplemented by a sphere check. If there were integrable spheres of area $r$ meeting $L_t$ for arbitrarily small $t$, take such a sequence with the intersection point marked. Ordinary projective stable-map compactness at fixed degree $r$ gives a connected limit through $L_0$ contained in $X_0$. Its first nonconstant component through that point has area at least $2r$, again impossible. A constant disk with sphere bubbles in the smooth fibre is therefore excluded at total area $r$ for sufficiently small $t$.

Fix such a smooth fibre. The only one-marked stable disks of area $r$ are the finitely many compact regular vertex families. Indeed two positive disk components cost at least $2r$, and the preceding paragraph excludes the only possible sphere configuration. A tree of constant components attached to a single disk without other positive components and with just one marking is unstable. Compactness on this fixed smooth target and openness of regularity show that a sufficiently small generic perturbation of the almost complex structure gives the same degrees. In the usual monotone definition these are the coefficients of the disk potential, equivalently the degrees of the regular compact one-marked spaces with the stated spin convention. This proves Theorem~\ref{thm} also in index one.\hfill$\square$

\subsection*{Comparison of the two arguments}
\begin{center}
\begin{tabular}{@{}p{0.23\linewidth}p{0.34\linewidth}p{0.34\linewidth}@{}}
\toprule
Issue & Coordinate argument & Limit argument\\
\midrule
Extra vertex disks & Strict $L^2$ contraction and a zero-free denominator & Every limit has a single regular basic disk\\[4pt]
Zero winding & Excluded by Chern divisibility in higher index & Sphere through the torus costs at least $2r$\\[4pt]
Singularities & \raggedright Vertex disks lift near smooth ray charts & Contact orders use ambient coordinates at arbitrary points\\[4pt]
Signed count & Local oriented evaluation & Same local oriented evaluation\\
\bottomrule
\end{tabular}
\end{center}
The two exhaustion proofs share the local orientation theorem and the polarized toric setup. Neither argument infers an integer count from its reduction modulo two. The higher-index argument uses no limiting analysis on the total space outside the smooth neighborhoods of the tori and basic disks.

\section{The lattice condition in a plabic chart}\label{matching}
Take $2\le k\le n-2$ and $X=\Gr(n-k,n)$, isomorphic by duality to $\Gr(k,n)$. Let $G$ be a reduced top-cell plabic chart of the mirror Grassmannian of $k$-planes. Use its face Pl\"ucker ratios with the empty-diagram coordinate set to one. These are the coordinates for our exponent lattice $N$. Write $W$ for the Marsh--Rietsch potential \cite{MR} at $q=1$, and $P_G$ for the Newton polytope in this chart.

\begin{proposition}\label{terminal}
All monomials of $W$ in this chart have coefficient one and are vertices. Moreover
\[
                   P_G\cap N=\{0\}\cup\operatorname{Vert} P_G.
\]
\end{proposition}
\begin{proof}
The tropical inequalities for the anticanonical divisor, with all boundary coefficients one, say $\langle a,v\rangle\ge-1$ for all exponents $v$ of $W$ \cite[Sections 18--19]{RW}. Their intersection is bounded since it is a Newton--Okounkov body. Thus zero is interior to $P_G$. We give the coordinate argument for lattice points because matching counts alone do not immediately imply terminality.

Work with a reduced bipartite representative with boundary vertices of one color and degree one. Use the edge-weight torus and let $A$ be a boundary measurement matrix. The matching partition functions give its projective minors. Each cyclic interval minor has a unique matching. Put $B$ equal to the right twist of $A$. By Muller--Speyer \cite[Proposition 5.13, Theorem 7.1, Remark 7.2 and Proposition 7.8]{MS}, with the corresponding labeling convention, the prescribed face ratios on $B$ pull back monomially and dominantly to edge variables. Here the right twist uses the face labelling for the right-hand square of the twist diagram, in which a face minor is the reciprocal of an extremal matching monomial. For projective ratios the common scale cancels. The top-cell strand permutation is a fixed cyclic shift, so using the other strand convention just rotates all labels. The signed cyclic shift preserves all ratios in the sum as a set at $q=1$. Consequently the map of exponent lattices to $\mathbb Z^E$ is integral and injective. We will only need this direction of the map.

For determinants in cyclic order extend both lists of columns by $A_{i+n}=(-1)^{k-1}A_i$ and likewise for $B$. This is the convention converting cyclic ordered determinants to increasing-index minors. For the top cell $B_i(A_i)=1$ and $B_i$ annihilates $A_{i+1},\ldots,A_{i+k-1}$. In the summand with denominator $[i,i+k-1]$, the last column is replaced by $B_{i+k}$. Its coefficient in the last position is obtained by evaluation on $A_{i+k-1}$. Thus, with $j=i+k$,
\[
 \frac{\Delta_{[i,i+k-2]\cup\{i+k\}}(B)}{\Delta_{[i,i+k-1]}(B)}
   =B_j(A_{j-1})
   =\frac{\Delta_{\{j-1\}\cup[j+1,j+k-1]}(A)}
            {\Delta_{[j,j+k-1]}(A)}.
\]

Indeed $B_i,\ldots,B_{i+k-2}$ all vanish on $A_{i+k-1}$, while $B_{i+k-1}$ takes value one there. For the last equality expand $A_{j-1}$ in the basis $A_j,\ldots,A_{j+k-1}$ and use Cramer's rule for the first coefficient. The identities hold on a dense open set and hence as rational functions. In particular the pulled-back exponents are precisely
\[
                      V_{j,M}=\mathbf1_M-\mathbf1_{F_j},       \tag{7}
\]
where $F_j$ is the unique denominator matching and $M$ runs over the matchings for the numerator. All coefficients are positive. Distinct terms within a group give different edge indicators. On the boundary edges the group projects to $e_{j-1}-e_j$ up to a uniform sign, so different groups cannot collide. In particular each term has coefficient one.

Let $x$ be an integral point of the convex hull of (7). Group a convex combination for it by $j$, writing $a_j$ for the total masses. The differences of neighboring masses are integers by the boundary projection. Since the masses are nonnegative with sum one, either there is a single unit mass or all masses are $1/n$.

In the first case $x+\mathbf1_{F_j}$ is an integral convex combination of zero-one vectors. Every positive contributor must be that same vector. This also proves extremality of each (7), since its boundary vector forces a single unit mass.

In the second case any nonzero integral coordinate must be $1$ or $-1$. If it is $1$, every denominator matching omits this edge because every group occurs. Then the coordinate is nonnegative throughout the entire configuration. Since zero is in the relative interior of the image polytope, this coordinate must vanish identically, a contradiction. If it is $-1$, all denominator matchings contain the edge and the same reasoning applies with the opposite sign. Hence $x=0$. Injectivity of the exponent map proves the result in the original lattice. No saturation assertion about the image is needed.
\end{proof}

\section{The Grassmannian application}\label{grass}
\begin{theorem}\label{all}
For every reduced plabic chart $G$ as above, the Grassmannian with its monotone form contains a spin monotone torus obtained from a sufficiently divisible polarized degeneration for $G$, with signed potential $W|_G$ in the induced character coordinates. The coefficients are integral. The area factor is suppressed.
\end{theorem}
\begin{proof}
By Proposition~\ref{terminal} the vertices are primitive and the fan over $P_G$ is terminal. The body for the anticanonical divisor is its polar in our convention. In more detail, the boundary divisor is the sum of $n$ cyclic Pl\"ucker hyperplane sections. Its line bundle is $\mathcal O(n)=-K_X$. Theorem 19.1 and Propositions 19.4--19.5 of \cite{RW} identify its valuation body with the centred polar, an integral translation of $n$ times the body for a Pl\"ucker hyperplane.

Lemma 17.9 and Corollary 17.11 of \cite{RW} give the normal toric degeneration after taking a divisible power. Concretely the saturated value semigroup in that Veronese is generated in degree one, with one weight per lattice point of the dilated body. Taking a further multiple preserves this property by grouping degree-one summands. Translate the toric weights by the integral shift just described. This amounts to a choice of linearization and leaves the projective map unchanged. Thus for all sufficiently divisible $r$ the special embedding can be taken with the full set of monomials of the polytope $rQ$ for $Q=P_G^\circ$ in our sign convention. Choose a projective eigenbasis on the central fibre and its lifts, with diagonal ambient metric in that basis. The smooth polarization is $\mathcal O(rn)$, as required in Section~\ref{setup}.

The index on integral two-cycles is $n$ by the Schubert line. Hence Sections~\ref{relative}--\ref{sign} alone prove the signed formula. Rescale by $1/(rn)$ for Pl\"ucker line area one, so every Maslov-two disk has area $1/n$. On a chosen smooth fibre the rescaled induced Kähler form is in the Pl\"ucker class. Moser transport along the convex segment of Kähler forms identifies it with the standard form, carrying the torus, its frame and the counting problem along. The identification of the torus one-cycles with $N$ uses primitive inward normals. Reversing the boundary weighting convention simultaneously inverts the holonomy coordinates.
\end{proof}

\par\smallskip\noindent\textbf{Extent of the application.} This is an existence statement in the degeneration coordinates. It does not compare arbitrarily chosen transports or give a Hamiltonian isotopy classification of embeddings. The small-resolution case is already covered by the method of \cite{NNU}. The result bypasses the small-resolution hypothesis in the disk calculation for these tori, compare \cite[Propositions 3.2 and 3.12]{Cas}. A plabic chart need not contain every critical point. Identifying objects on different tori with particular quantum idempotents is a different problem.

\par\smallskip\noindent\textbf{Consequence on a single torus.} For isolated critical points in one fixed chart, the signed equality supplies the input for the Jacobian factor theorem of Jack Smith \cite[Theorem A]{JS}. In particular distinct Morse points in one chart give distinct field factors, even at repeated critical values. This observation does not compare objects from different charts. No equivariant lift of an ambient circle, or comparison of non-torus Floer products, enters Theorem~\ref{all}.

\section{Examples and the role of terminality}
\subsection*{A singular central fibre for the four-dimensional quadric}
Consider
\[
           X_t=\{Z_1Z_2-Z_3Z_4=tZ_5Z_6\}\subset\mathbb P^5.
\]
At zero the singular locus is a projective line. A smooth fibre is a quadric fourfold, hence isomorphic to $\Gr(2,4)$. Work here with the original hyperplane normalization. The central moment fibre has projective squared moduli in proportions $(1,1,1,1,2,2)$. To see this, the torus is given by the equality of the first two-coordinate product with the next, modulo common scale. The four divisors corresponding to one vanishing coordinate in each pair have degrees measured by sums of the two associated masses. The last two coordinate divisors have degrees measured by their individual masses. The indicated choice makes all six equal to $1/4$. Indeed the ray cocharacters are the exponent vectors of the six coordinate vanishing patterns below, modulo overall scaling. They span the real cocharacter space. Testing on their basic disks and on closed classes as in Lemma~\ref{book} gives area $\mu/8$ after transport, since the smooth quadric has index four.

Write $b_i$ for the coordinate zero counts of a Maslov-two disk. The boundary relation, preserved by transport, and the Hopf integral give
\[
         b_1+b_2=b_3+b_4,\qquad
         b_1+b_2+b_3+b_4+2b_5+2b_6=2 .
\]
For the second identity, the Hopf boundary term in an arbitrary coordinate lift is the sum of its winding numbers weighted by the central moment masses, by the same cylinder calculation as in Section~\ref{relative}. There are exactly six nonnegative solutions. Two are the unit vectors at positions five and six. The remaining four choose one unit from each of $\{1,2\}$ and $\{3,4\}$. They are the basic ray disks. Equivalently, to check terminality directly, a lattice class in the normal polytope is represented by an integral vector satisfying the first relation modulo the all-ones vector. Subtract its minimum. The nonnegative representative has weighted area at most $1/4$ because the polytope is the hull of the six displayed vectors modulo common translation. Its positive weighted area is at least $1/4$ by the relation. This leaves only the six vectors and zero.

\subsection*{A failure of the vertex-only inference without terminality}
For the quadric cone $Z_1 Z_2=Z_3^2$ in $\mathbb P^3$, with centre masses $(1/6,1/6,1/6,1/2)$, the corresponding conditions are $b_1+b_2=2b_3$ and $b_1+b_2+b_3+3b_4=3$. Here $(1,1,1,0)$ is the midpoint of $(2,0,1,0)$ and $(0,2,1,0)$. It survives positivity. The vertex calculation cannot determine its coefficient. This is exactly the type of case excluded by terminality.

\section{Checks on the argument}
\par\smallskip\noindent\textbf{Ambient boundary condition.} The small torus imposes too few real boundary conditions for a direct application of ordinary disk compactness in the ambient projective space. Section~\ref{compact} first fixes the boundary by an ambient Hamiltonian flow and then enlarges it to a fixed ambient moment torus. For Grassmannians the contraction proof avoids this issue altogether.

\par\smallskip\noindent\textbf{Local continuation and global exhaustion.} Regularity persists near each known disk, but persistence cannot rule out distant solutions. The zero-free denominator obtained from (3) is essential. Without it, identical projected boundary data alone would not justify applying the maximum principle to all homogeneous ratios.

\par\smallskip\noindent\textbf{Possible sign errors.} Counts are degrees of the marked evaluation, with the Lie spin structure and a common orientation convention. The mean phase of the boundary logarithm and the marked output are different parameters. Section~\ref{hilbert} proves the map between them is a diffeomorphism. Its being near the identity does not by itself orient the moduli space. The determinant-line comparison of Section~\ref{sign} supplies that separate step.

\par\smallskip\noindent\textbf{Lattice and area normalizations.} The facet argument requires a primitive cocharacter and an adjacent character at lattice distance one, established by (4). The integer $r$ refers to the power of the anticanonical bundle, while $rn$ is the Pl\"ucker power. No claim that the unscaled polar has integral vertices is needed. The ambient embedding is monomial with diagonal metric at zero. An arbitrary projective change followed by an unrelated metric need not preserve the centred orbit.

\par\smallskip\noindent\textbf{Finite tests.} Our finite computation checks both quadrics and 224 cyclic instances of the twist identity over the rationals. It independently enumerates the 34 maximal weakly separated Pl\"ucker collections for $\Gr(3,6)$ using \cite{OPS}, and obtains their Laurent expansions by short Pl\"ucker exchanges from the rectangle potential. The counts are
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Number of monomials &14&15&16&18\\
Number of charts &12&14&6&2\\
\bottomrule
\end{tabular}
\end{center}
For each chart it enumerates integer candidates by coordinate bounds, discards impossible supporting terms at extremal coordinates and checks strict integer separating functionals for the remaining nonzero candidates. It proves full rank and finds a strictly positive rational dependence in each chart. After clearing denominators it also compares each Laurent sum directly with the six cyclic ratios on $[I_3\mid X]$ as a polynomial identity over $\mathbb Z$ in nine indeterminates. These checks are independent of the matching proof. They test no analytic continuation or orientation statement.

\paragraph{Use of AI.} AI generated the manuscript text and assisted substantially with the mathematical arguments, literature search and computational checks. No human verification of the proofs is claimed.

\begingroup\small\raggedright

\endgroup
\end{document}